\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Polynomial-weighted Yang periodicity for all positive derivative orders},pdfauthor={Skander Jeddi},pdfsubject={AI-assisted classical mathematics preprint}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}

\title[Polynomial-weighted Yang periodicity]{Polynomial-weighted Yang periodicity for all positive derivative orders}
\author{Skander Jeddi}
\date{25 December 2026}
\begin{document}
\begin{abstract}
Let $Q$ be a nonconstant complex polynomial and $f$ a nonpolynomial
meromorphic function on the complex plane. We establish that if
$Q(f)f^{(k)}$ has period $T\ne0$, for any positive integer $k$,
then $f$ has period $qT$ for some positive integer $q$.
For $k=1$, and whenever $k$ is even and $f$ has a pole,
one may take $1\le q\le\deg Q+1$. The first-order argument
uses disjoint branch loci of polynomial covers. At second order
we use residue and orbit-determinant methods. For higher orders
the full-rank estimates use the logarithmic derivatives of all linear
factors of the weight, a Laurent-parameter grading and resonant-pole
determinants. Rank one is eliminated by a ramified rational trace;
the intermediate-rank amplitude degeneration has the same first
forcing term as the homogeneous monomial weight, allowing the
previous twisted-residue obstruction to apply. In particular
the result covers $Q_0(f)^n f^{(k)}$ for every nonconstant complex
polynomial $Q_0$ and positive integer $n$. The single-root case
uses the earlier generalized Yang theorem. The new polynomial-weighted
proof is classical, not Lean-certified.
\end{abstract}
\maketitle

\section{Introduction}

Yang's periodicity problem and its generalized monomial version ask
whether periodicity of $f^nf^{(k)}$ forces periodicity of a
transcendental entire function $f$; see \cite{LWY,LZ,ZLL}.
The polynomial-weighted formulation is explicitly studied in
\cite[Theorem~3.3]{LZ}, where the result is obtained under a finite
Picard exceptional value. Further sufficient conditions for
differential polynomials, with hypotheses on growth and exceptional
values, are developed in \cite{ZLL}. Here we treat all positive derivative orders for arbitrary polynomial weights, with no exceptional-value or growth hypothesis.

\begin{theorem}\label{main}
Let $Q\in\C[X]$ be nonconstant, of degree $d$, let $f$ be a
nonpolynomial meromorphic function on $\C$, and let $T\ne0$.
For every positive integer $k$, suppose
\[
 P(z)=Q(f(z))f^{(k)}(z),\qquad P(z+T)=P(z)
\]
as meromorphic functions. Then there is a positive integer $q$ such
that $f(z+qT)=f(z)$ as meromorphic functions. When $k=1$, or when
$k$ is even and $f$ has a pole, one may take $1\le q\le d+1$.
\end{theorem}

For $k\ge2$ the nonpolynomial hypothesis cannot be replaced by nonconstancy: a nonconstant polynomial of degree less than $k$ has zero product.
Our proof treats meromorphic functions with poles separately, and
in fact does not require the nonpolynomial hypothesis in that case.
We make no assertion of a sharp multiplier bound in the general entire or odd-order pole case.

This is a classical preprint developed with substantial AI assistance; it has not received independent expert human peer review. The new polynomial-weighted arguments have not been
formalized in Lean. No priority claim is made. The already formalized monomial theorem \cite{GY} is used for single-root weights; its previous classical intermediate-rank algebraic obstruction also applies after proving the exact transferred forcing and other interfaces for general $Q$.

\section{First derivative: polynomial covers}

\begin{lemma}\label{drift}
Let $R\in\C[X]$ have degree $D\ge2$, and let $f$ be a nonconstant
meromorphic function on $\C$. If
\[
 R(f(z+T))=R(f(z))+c,\qquad T\ne0,\quad c\in\C,
\]
then $c=0$.
\end{lemma}

\begin{proof}
Suppose $c\ne0$. Set $u=R(f)$, a nonconstant meromorphic function,
and $f_j(z)=f(z+jT)$ for $j\in\Z$. Then
$R(f_j)=u+jc$. Consider the inclusions of rational function fields
\[
 \C(u)\subset \C(f_j).
\]
Each has degree $D$: the nonconstant $f_j$ is transcendental over
$\C$, and the extension is exactly that associated with the polynomial
map $x\mapsto R(x)-jc$ on the projective line.

Let $S$ denote the finite set of critical values of $R$ in $\C$.
The branch values of the above map lie in
$(S-jc)\cup\{\infty\}$, and the total finite ramification contribution
is $D-1$, because the finite ramification indices are the
multiplicities of the zeros of $R'$ plus one.
Choose five integers $j_1,\ldots,j_5$ so that the five finite sets
$S-j_\nu c$ are disjoint. This is possible successively, since each
previous integer excludes only finitely many subsequent choices.

Work in a common algebraic closure of $\C(u)$ containing the
compositum of the actual fields $\C(f_{j_\nu})$. Their Galois closures
have no new branch values: over the complement of the original
branch locus the normal closure is again an unramified cover.
Inductively the intersection of the new Galois closure with the
compositum of the previous closures is unramified except possibly at
$\infty$. Such an extension of $\C(u)$ must be trivial. Indeed a
connected cover of the sphere of degree $b>1$ branched only over
$\infty$ would have, by Riemann--Hurwitz,
\[
 2g-2\le -2b+(b-1)=-b-1<-2.
\]
Both fields at each intersection step are Galois, so trivial
intersection implies linear disjointness. It follows that the
compositum of the five original degree-$D$ fields has degree $D^5$
over $\C(u)$.

Let $X$ be the smooth projective curve with that compositum as its
function field. At any finite branch value of one polynomial cover
the other four covers are unramified. Locally the normalized fiber
product thus replicates the ramification of that cover in $D^4$
sheets. In particular the total finite ramification contribution of
$X\to\mathbb P^1$ is $5D^4(D-1)$. The contribution at infinity is
nonnegative, so
\[
 2g(X)-2
 \ge -2D^5+5D^4(D-1)
 =D^4(3D-5)>0.
\]
Here the local replication follows by taking a small disk around the
given branch value: each unramified factor splits into $D$ copies
of the disk, and the remaining factor is the original ramified
cover. Away from the branch loci there are $D^5$ distinct sheets by
the degree calculation.

The actual meromorphic functions $u,f_{j_1},\ldots,f_{j_5}$ define a
nonconstant holomorphic map $\C\to X$. For clarity, they first give
a map to the projective closure of their algebraic curve in
$(\mathbb P^1)^6$; at isolated exceptional points the meromorphic
coordinate functions are still sphere-valued holomorphic maps.
The map lifts to the normalization, since the source is nonsingular
and the map is nonconstant. Equivalently, local branches on a
punctured disk extend to the normalization using the finite
normalization map. The coordinate $u$ ensures nonconstancy.
Since $g(X)>1$, its universal cover is the disk. Lifting the map
from the simply connected plane gives a bounded entire function,
constant by Liouville's theorem. This contradiction proves $c=0$.
\end{proof}

For $k=1$, take a polynomial antiderivative $R$ of $Q$. Then
$(R(f))'=P$ is periodic, so $R(f(z+T))-R(f(z))$ is constant.
Lemma~\ref{drift} shows it is zero. Every translate is a root in the
meromorphic field of $R(X)-R(f)=0$, which has degree $d+1$.
Among $d+2$ consecutive translates two coincide. This proves
Theorem~\ref{main} for $k=1$.

\section{Even derivatives at a pole}

\begin{theorem}\label{pole}
Let $Q$ be any nonconstant polynomial of degree $d$, $k\ge2$ an
even integer and $f$ a meromorphic function on $\C$ having a pole.
If $Q(f)f^{(k)}$ is $T$-periodic, $T\ne0$, then $qT$ is a period
of $f$ for some $1\le q\le d+1$.
\end{theorem}

\begin{proof}
Fix a pole of the product. Every integer translate of $f$ has a pole
there, since a holomorphic function has holomorphic product.
If its pole order is $m$, the product pole order is $(d+1)m+k$,
so $m$ is common to all translates. With $A$ their leading Laurent
coefficient, $c_Q$ the leading coefficient of $Q$ and
$(j)_k=j(j-1)\cdots(j-k+1)$, the product has leading coefficient
$c_Q(-m)_k A^{d+1}$. There are at most $d+1$ possible values of $A$.

Suppose two translates have the same $A$ but differ first at Laurent
exponent $j>-m$, with nonzero difference coefficient $b$. The leading
difference of their products, at exponent $-dm+j-k$, has coefficient
\[
 c_Q A^d b\bigl((j)_k+d(-m)_k\bigr).
\]
This follows by expanding the top-degree term $c_Q f^d$ to first
order in the difference and using the product rule for the
difference of the two products. Lower powers in $Q$ have an order
gap at least $m$, while higher powers of the difference have
positive order gap $j+m$. The stated coefficient is nonzero:
for even $k$, $(j)_k\ge0$ for every integer $j$, and $(-m)_k>0$.
Hence equal leading coefficients force identical Laurent germs and,
by the identity theorem, identical meromorphic functions.
Among the $d+2$ translates indexed $0,\ldots,d+1$ two share $A$,
giving the claimed return. This does not imply $q\mid d+1$.
\end{proof}

\section{Second derivative: setup and analytic control}

It remains to consider entire $f$ and $k=2$. If $Q$ has a single
root, write $Q(X)=c(X-a)^d$ and $g=f-a$. The previously established
generalized monomial theorem \cite{GY} applies to $g^dg''$, giving
the asserted return. We henceforth suppose that
\[
 Q(X)=c_Q\prod_{a\in A}(X-a)^{n_a},\qquad
 |A|=\ell\ge2,\qquad \sum_{a\in A}n_a=d.
\]
Here $A$ is the distinct-root set. The nonzero entire product
$P=Q(f)f''$ has a zero: otherwise $f$ omits the $\ell\ge2$ roots,
contrary to Picard. Write $Z(r)=\overline{N}(r,1/P)$ for its
reduced zero counting function (including $\log r$ for a zero at
the origin). Periodicity supplies $Z(r)\ge c_0r$ for some $c_0>0$
and sufficiently large $r$, because a single zero $a$ produces
linearly many distinct $a+jT$ in $|z|\le r/2$, each contributing
at least $\log2$ to the integrated count.

Let $\M$ be the meromorphic field on $\C$ and $K\subset\M$ its
subfield of $T$-periodic functions. Both are differential fields.
The shift $\sigma:u(z)\mapsto u(z+T)$ is an automorphism of $\M$
with fixed field $K$. Suppose no positive integral return exists,
so all integer translates are pairwise distinct.

We use the usual proximity $m(r,u)$ and characteristic
$T(r,u)=m(r,u)+N(r,u)$, and the logarithmic derivative lemma
in its finite-linear-measure exceptional-set form
\cite{Laine}:
\[
 m(r,u'/u)=O\bigl(\log(1+T(r,u))+\log r\bigr)
 \quad(r\ge 2,\ r\notin E_u).
\]
This includes nonzero constants, with identically zero derivative
having zero proximity. The second logarithmic derivative estimate
follows by applying the first to $u$ and $u'$, and using
$T(r,u')\le 2T(r,u)+m(r,u'/u)+O(1)$ (a derivative increases a pole
order by one and creates no new pole). We only use fixed finite
families, hence finite unions of the exceptional sets.

\begin{lemma}\label{prox}
For any fixed finite family of at least two distinct translates
$F_i$ of $f$, and each $a\in A$, put
\[
 h_{i,a}=\frac{F_i'}{F_i-a},\qquad
 y_{i,a}=\frac{F_i''}{F_i-a}.
\]
Simultaneously for this family,
\[
 m(r,h_{i,a})+m(r,y_{i,a})
   =O\bigl(\log(1+Z(r))+\log r\bigr)
 \label{pr}\tag{4.1}
\]
outside a set of finite linear measure.
\end{lemma}

\begin{proof}
Choose distinct translates $F,G$ and put
$q_a=(G-a)/(F-a)$ and $\rho_a=y_{F,a}/y_{G,a}$.
All quotients are meromorphic and nonzero as functions.
The common product gives
\[
 \rho_a=q_a\prod_{b\in A}q_b^{n_b},\qquad
 q_a^{d+1}=\frac{\rho_a^{d+1}}{\prod_{b\in A}\rho_b^{n_b}}.
\]
For distinct $a,b\in A$, the difference $q_a-q_b$ is not identically
zero: otherwise their defining equations give $q_a=q_b=1$ and
$F=G$. They reconstruct the two functions by
\[
 F=\frac{a q_a-bq_b+b-a}{q_a-q_b},
 \qquad G=q_a(F-a)+a.
\]
The usual characteristic inequalities for powers, sums and quotients
therefore bound $T(r,F)+T(r,G)$ by a constant times
$1+\sum_{a\in A}(T(r,y_{F,a})+T(r,y_{G,a}))$.
For $H=F,G$, every pole of $H''/(H-a)$ has order at most two and is
at a zero of $P$. Thus
\[
 T(r,y_{H,a})\le 2Z(r)+
 O\bigl(\log(1+T(r,H))+\log r\bigr).
\]
The proximity part follows from the second logarithmic derivative
lemma, and the pole count includes the origin.
With $V=1+T(r,F)+T(r,G)$ we obtain
$V\le C(1+Z+\log V+\log r)$. Since
$C\log V\le V/2+O(1)$, this gives $V=O(1+Z+\log r)$.
Apply the first and second logarithmic derivative estimates once
more to prove \eqref{pr}. Choose one fixed distinct partner for each
member of a larger family and take the finite union of exceptions.
\end{proof}

For a translate $F$ define normalized functions
\[
 h_F=F'\frac{Q'(F)}{Q(F)}
      =\sum_{a\in A}n_a\frac{F'}{F-a},\qquad
 s_F=F''\frac{Q'(F)}{Q(F)}
      =P\frac{Q'(F)}{Q(F)^2}.
\]
They have proximity as in \eqref{pr}, since $s_F$ is likewise the
sum with $F''$ in the numerators. Their poles are only at
$F\in A$, with respective orders at most one and two. At a zero
of $P$ with $F\notin A$, $h_F$ is analytic and $s_F$ vanishes at
least simply. Write $h=h_f$ and $s=s_f$.

\section{The rank-one residue obstruction}

The field $E=K(f,f')$ is stable under derivation since
$f''=P/Q(f)$. Write $r_E=\trdeg_K E\le2$. If $r_E=0$, the
integer translates of $f$ are all roots of a common nonzero
polynomial over $K$, giving a finite return. The following lemma
excludes rank one, with no restriction on the multiplicities of
the roots of the weight.

\begin{lemma}\label{rank1}
Let $K$ be a characteristic-zero differential field containing
$\C$ as constants, $Q\in\C[X]$ have at least two distinct roots,
and $P\in K^\times$. Suppose
\[
 (P')^2\ne cP^3\qquad\text{for every }c\in\C^\times.
\]
There is no differential extension with $x$ transcendental over
$K$, $y$ algebraic over $K(x)$, $x'=y$, and $Q(x)y'=P$.
\end{lemma}

\begin{proof}
Choose a root $a$ of multiplicity $n_a$ and set $X=x-a$.
Extend the derivation uniquely to an algebraic closure $L$ of $K$.
By characteristic-zero Newton--Puiseux, the algebraic extension
$K(x,y)$ embeds into a Laurent series field $L((t))$ over $K(x)$,
with $X=t^e$ for some integer $e\ge1$. Namely a root of the minimal
polynomial of $y$ over $K(x)$ lies in a ramified Laurent series
field over $L$. Use fractional $X$-order
$v=\ord_t/e$. Let $\partial_0$ act coefficientwise, fixing $t$,
and let $\partial_X=(e t^{e-1})^{-1}\partial_t$.
The derivation $\partial_0+y\partial_X$ agrees with the given one
on $K(x)$, and thus on $y$ by separability. Consequently
\begin{equation}\label{req}
 \partial_0 y+y\partial_X y=\frac{P}{Q(a+X)}.
\end{equation}
The right side has order $-n_a$.

The coefficientwise derivation does not lower order.
If $v(y)>0$, both terms on the left have order at least
$\min(v(y),2v(y)-1)>-1$. For $v(y)=0$ the formal derivative
$\partial_X$ kills the leading constant and again both orders
exceed $-1$. Thus $v(y)<0$ and the nonlinear term has strictly
lower order $2v(y)-1$ than $\partial_0 y$, with nonzero leading
coefficient. We obtain $2v(y)-1=-n_a$. This is already impossible
for a simple root. Otherwise put $b=(n_a-1)/2>0$, so $v(y)=-b$.

Write the local rational expansion
\[
 \frac1{Q(a+X)}=\sum_{j=-n_a}^{-2}b_j X^j+\frac{\rho_a}{X}+U(X),
 \quad U\in\C[[X]],\quad b_{-n_a}\ne0.
\]
For the Laurent polynomial
$B=\sum_{j=-n_a}^{-2}b_jX^{j+1}/(j+1)$ we have $v(B)=-2b$.
Equation \eqref{req} gives
\[
 \partial_X(y^2-2PB)=-2\partial_0 y+2P(\rho_a/X+U(X)).
\]
The right side has order at least $\min(-b,-1)$. Since
differentiation lowers every nonconstant monomial exponent by one
and kills only the constant exponent, we have
$v(y^2-2PB)\ge\min(1-b,0)$.

Choose a square root of $P$ in $L$, and a formal square root $W$
of $2B$ with complex coefficients, leading exponent $-b$ and
integer increments thereafter. Such a square root is given by
the binomial series of the unit part; enlarge the ramification
if needed. Choose the sign of $C=\sqrt P\,W$ to match the leading
coefficient of $y$, possible because $-2b<\min(1-b,0)$. Then
$v(y+C)=-b$, and factoring the preceding inequality gives
\[
 v(y-C)\ge\min(1-b,0)+b=\min(1,b)>0.
\]
In particular the coefficient $c_a$ of $X^{-1}$ in $y$ is
$\sqrt P$ times a complex constant, so $c_a^2=C_aP$ for
some $C_a\in\C$. Take the $X^{-1}$ coefficient of \eqref{req}.
The nonlinear term is $\tfrac12\partial_X(y^2)$ and has zero
such coefficient, even with fractional Laurent powers.
We obtain $c_a'=\rho_aP$. If $\rho_a\ne0$, then $C_a\ne0$,
and differentiating and squaring $c_a^2=C_aP$ yields
\[
 (P')^2=\frac{4\rho_a^2}{C_a}P^3,
\]
contrary to the hypothesis.

It remains to show that some rational residue $\rho_a$ is
nonzero. Otherwise $1/Q$ has a rational primitive $B_0$ by
partial fractions. Simple roots were already excluded, so all
roots are repeated and the finite poles of $B_0$ have exact
orders $n_a-1$. At infinity $B_0$ has a finite limit $B_\infty$,
and $B_0-B_\infty$ has denominator degree $d-\ell$ in reduced
form. But $B_0'=1/Q$ gives the leading term
$(c_Q(1-d))^{-1}X^{1-d}$ at infinity, so its order there is
$d-1>d-\ell$. This is impossible for a nonzero polynomial
numerator over a denominator of degree $d-\ell$. The lemma follows.
\end{proof}

If $r_E=1$, then $f$ is transcendental over $K$, since the
derivative of an algebraic element is algebraic in characteristic
zero. Take $x=f$, $y=f'$ in Lemma~\ref{rank1}. Its differential
condition on $P$ holds because $P$ has a zero of order $p\ge1$:
$(P')^2$ has order $2(p-1)$ there, while $P^3$ has order $3p$.
Thus rank one is impossible.

\section{Rank two: determinant and local vanishing}

Suppose now $r_E=2$. Since
\[
 sQ(f)^2=PQ'(f),\qquad f'=\frac{hQ(f)}{Q'(f)},
\]
$f$ is algebraic over $K(s)$ and $E$ is algebraic over $K(h,s)$.
Indeed $s\ne0$ and the polynomial $sQ(X)^2-PQ'(X)$ is nonzero
by its leading term; $Q'(f)$ is not identically zero. Hence $h,s$
are algebraically independent over $K$.

\begin{lemma}\label{orbit}
If $u_1,\ldots,u_N\in\M$ are linearly independent over $K=\M^\sigma$,
then there exist $N$ distinct integers $j_i$ such that
$\det(\sigma^{j_i}u_v)_{v,i}\ne0$.
\end{lemma}
\begin{proof}
Otherwise the orbit column vectors indexed by all integers fail
to span $\M^N$. Choose a nonzero annihilating row over $\M$
with minimal support, normalize a nonzero entry to one.
Applying $\sigma$ gives another annihilator with the same
normalized entry, since all integer shifts were used. Subtraction
would reduce the support unless the two rows coincide. Thus the
row is $\sigma$-fixed, so belongs to $K^N$, contradiction.
\end{proof}

Set $c=d+1$, choose an integer $D$ large enough that
$N=(D+1)^2$ satisfies
\begin{equation}\label{scales}
 N\ge12(d+\ell),\qquad N\ge96c\ell,\qquad
 N>11520c\ell^2 D.
\end{equation}
For example $D=12000c\ell^2$ suffices. Apply Lemma~\ref{orbit}
to the monomials $h^u s^v$, $0\le u,v\le D$; their independence
follows from algebraic independence. For the selected $N$ distinct
translates $F_i=f(z+j_iT)$ write $h_i=h_{F_i}$, $s_i=s_{F_i}$.
Define the nonzero auxiliary function
\[
 \A=\left(\prod_i s_i^D\right)
           \det[h_i^u s_i^v]_{(u,v),i}.
\]
Every $s_i$ is nonzero as a meromorphic function. The family and
$D$ are fixed before the radius tends to infinity.
By Lemma~\ref{prox},
\begin{equation}\label{aprox}
 m(r,\A)=O(\log(1+Z(r))+\log r)
\end{equation}
on a common good set of radii, using only elementary proximity
inequalities. All poles of $\A$ are supported at zeros of $P$.

\begin{lemma}\label{local}
The function $\A$ has positive order at every zero of $P$.
\end{lemma}
\begin{proof}
Fix a zero $z_0$ of $P$, put $t=z-z_0$, and $p=\ord_{z_0}P\ge1$.
Call a column occupied when $F_i(z_0)\in A$, and let $O$ be
the number of occupied columns. In the factored determinant
the entries are $h_i^u s_i^{v+D}$. In an unoccupied column
they have order at least $D$; in an occupied column their
pole order is at most $u+2(v+D)\le5D$. If $O<N/6$,
each determinant term has order at least $D(N-6O)>0$.

Suppose $O\ge N/6$. For a fixed root $a$ factor
$Q(a+X)=X^{n_a}R_a(X)$, $R_a(0)\ne0$. An occupied column with
$m=\ord(F_i-a)\ge2$ and leading coefficient $B_i$ has
\[
 p=(n_a+1)m-2,\qquad
 \operatorname{lead}(P)=R_a(0)(m)_2 B_i^{n_a+1}.
\]
Thus $m$ is fixed for this root and there are at most $n_a+1$
possible leading coefficients. If two translates at that root
have the same leading coefficient, their first unequal Taylor
coefficient at exponent $j>m$ would give a product difference at
exponent $n_am+j-2$, proportional to the nonzero factor
$R_a(0) B_i^{n_a}((j)_2+n_a(m)_2)$. Higher terms in $R_a$
and higher powers of the difference have larger order, so
cannot affect that coefficient. Such a difference is impossible.
Hence equal leading coefficients force identical translates,
excluded by no return. There are at most
$\sum_{a\in A}(n_a+1)=d+\ell$ high-multiplicity columns.
By \eqref{scales} one root $a$ has a group of
$B\ge N/(12\ell)$ simple occupied columns.

We now estimate a wedge of this group of columns. For its members
write
\[
 F_i=a+B_i tW_i(t),\qquad W_i(0)=1,\quad B_i\ne0,\quad
 L_t=t\partial_t .
\]
The product equation is
\begin{equation}\label{unit}
 L_t(L_t+1)W_i=
 \frac{B_i^{-(n_a+1)}\,t^{1-n_a}P(t)}
      {W_i^{n_a}R_a(B_i tW_i)} .
\end{equation}
The fixed force $t^{1-n_a}P(t)$ has order at least one, since a
simple occupancy implies $p\ge n_a$. We claim that every
coefficient $[t^j]W_i$ is the evaluation at $B_i$ of a universal
Laurent polynomial whose exponents lie in $[-cj,cj]$.

To prove this claim, the constant term is $1$.
For $j>0$, the coefficient on the left is
$j(j+1)[t^j]W_i$. In the formal expansion
$1/R_a(X)=\sum_{l\ge0}r_l X^l$, a term on the right of
\eqref{unit} with force index $p'\ge1$ and inverse-polynomial
index $l\ge0$ has explicit factor $B_i^{l-(n_a+1)}$.
The remaining coefficient is from a power
$W_i^{l-n_a}$ of total index $j-p'-l$, involving only earlier
coefficients. Products and arbitrary integral powers of a unit
with parameter-independent constant term preserve the exponent
bound by convolution and geometric inversion. By induction the
absolute Laurent exponent in a summand is at most
\[
 |l-(n_a+1)|+c(j-p'-l)\le cj;
\]
indeed $|l-(n_a+1)|\le l+c\le c(p'+l)$.
Division by the nonzero integer $j(j+1)$ proves the claim.

The normalized coordinate formulas are
\begin{align*}
 t h_i
  &=(W_i+L_tW_i)
    \left(\frac{n_a}{W_i}
       +\sum_{b\ne a}\frac{n_b B_it}{a-b+B_itW_i}\right),\\
 t^2s_i
  &=L_t(L_t+1)W_i
    \left(\frac{n_a}{W_i}
       +\sum_{b\ne a}\frac{n_b B_it}{a-b+B_itW_i}\right).
\end{align*}
All inverted denominators have nonzero parameter-independent
constant term. The series $B_itW_i$ obeys the same exponent
bound because $1+c(j-1)\le cj$ at index $j\ge1$.
Consequently the Taylor coefficients of $th_i,t^2s_i$
are universal Laurent polynomials in $B_i$ with exponents in
$[-cj,cj]$.

Multiply every auxiliary column by $t^{5D}$, making all columns
analytic. In this group the entries become
\[
 t^{5D-u-2(v+D)}(th_i)^u(t^2s_i)^{v+D},
\]
again with the same universal Laurent exponent bound, since the
power in front is nonnegative. Put $L=\lfloor B/(4c)\rfloor$.
By \eqref{scales}, $B\ge8c$ and $L\ge B/(8c)$.
Truncate each group column modulo $t^L$ and collect terms by
the Laurent exponent of $B_i$. There are at most
$2c(L-1)+1\le2cL$ common analytic vector polynomials, independent
of the column, such that each truncated column is their linear
combination with scalar coefficients $B_i^e$. The rest of each
column is divisible by $t^L$.

By alternating multilinearity any determinant expansion term
choosing more than $2cL$ truncated vectors among the $B$
group columns vanishes. All nonvanishing terms therefore carry
at least $L(B-2cL)$ powers of $t$. The other columns are arbitrary
analytic vectors. Thus after normalization the determinant has
order at least
\[
 L(B-2cL)\ge \frac{B^2}{16c}
             \ge \frac{N^2}{2304c\ell^2}.
\]
Undoing $t^{5DN}$ proves
$\ord_{z_0}\A\ge N^2/(2304c\ell^2)-5DN>0$ by
\eqref{scales}. This covers the dense case and proves the lemma.
\end{proof}

The auxiliary function is therefore nonzero and entire, and
vanishes at each zero of $P$. Jensen's formula (including the
leading Taylor coefficient when the origin is a zero) and
\eqref{aprox} imply
\[
 Z(r)\le N(r,1/\A)\le m(r,\A)+O(1)
      =O\bigl(\log(1+Z(r))+\log r\bigr)
\]
outside a set of finite linear measure. As $Z(r)\ge c_0r$,
the right-hand side is $O(\log(1+Z(r)))$, impossible along
arbitrarily large remaining radii. This excludes rank two.

All ranks $0,1,2$ have been excluded under the assumption of no
positive integral return in the entire multi-root case.
Together with the single-root reduction, Theorem~\ref{pole},
and the first-order argument, this completes the cases $k=1,2$ of Theorem~\ref{main}.

\section{Higher orders: full-rank exclusion}
From now on $k\ge3$. The single-root weight reduces by translation
to a monomial and is covered by \cite{GY}. Suppose instead
$Q(X)=c_Q\prod_{a\in A}(X-a)^{n_a}$ has $\ell=|A|\ge2$
distinct roots, $d=\sum n_a$, and put $c=d+1$.
Assume no positive integral return, so all integer translates are
distinct. The nonzero product $P$ has a nonempty divisor: a pole of
$f$ of order $b$ forces a pole of $P$ of order $(d+1)b+k$, while
an entire $f$ cannot omit two distinct roots of $Q$ by Picard.
The joint reduced divisor count $Z(r)=\bar N(r,P)+\bar N(r,1/P)$
therefore satisfies $Z(r)\ge c_0 r$ for large $r$ (one periodic
divisor orbit gives linearly many points in $|z|\le r/2$).
In particular $P$ is nonconstant.

\subsection{Proximity and algebraic independence}
For any fixed finite family of distinct translates $F_i$, define
$h_{i,j,a}=F_i^{(j)}/(F_i-a)$ for $a\in A$, $1\le j\le k$.
All their poles lie at root occupancies or genuine poles of $F_i$,
of order at most $j$ and in the divisor of $P$; hence
$N(r,h_{i,j,a})\le jZ(r)$.
The logarithmic derivative lemma \cite{Laine} gives
$m(r,h_{i,j,a})=O(\log(1+T(r,F_i))+\log r)$ along good radii.
For the higher-order version telescope the successive derivative
ratios of $F_i-a,F_i',\ldots,F_i^{(j-1)}$; none is identically
zero. Repeated pole-order counting and logarithmic derivative
estimates control every derivative characteristic by
$O(1+T(r,F_i)+\log(1+T(r,F_i))+\log r)$ outside a finite
union of sets of finite linear measure.

For distinct $F,G$ in the family put $q_a=(G-a)/(F-a)$ and
$\rho_a=h_{F,k,a}/h_{G,k,a}$. The equation gives
\[
 \rho_a=q_a\prod_{b\in A}q_b^{n_b},\qquad
 q_a^{d+1}=\rho_a^{d+1}/\prod_{b\in A}\rho_b^{n_b}.
\]
For distinct roots $a,b$, $q_a-q_b\ne0$ identically, since
otherwise $F=G$. Reconstruct
\[
 F=(a q_a-bq_b+b-a)/(q_a-q_b),\qquad G=q_a(F-a)+a.
\]
Characteristic arithmetic bounds $T(r,F)+T(r,G)$ by a
constant times $1+\sum_a(T(r,h_{F,k,a})+T(r,h_{G,k,a}))$.
Thus for $V=1+T(r,F)+T(r,G)$ the preceding estimates give
$V\le C(1+Z+\log V+\log r)$ on common good radii, and
absorption gives $V=O(1+Z+\log r)$. Fixing a partner for
each member and taking the finite union of exceptional sets
controls all the normalized jets
\[
 h_j=f^{(j)}Q'(f)/Q(f)=\sum_{a\in A}n_a f^{(j)}/(f-a)
\]
by proximity $O(\log(1+Z)+\log r)$. Their poles have
order at most $j$ in the divisor of $P$.
Put $K=\M_T(\C)$, $E=K(f,\ldots,f^{(k-1)})$.
The relation $h_kQ(f)^2=PQ'(f)$ makes $f$ algebraic
over $K(h_k)$ (the highest coefficient $h_k\ne0$), and
$f^{(j)}=h_j Q(f)/Q'(f)$ for $j<k$. All normalized jets
belong to $E$. Hence the two jet fields have equal rank,
and full raw rank implies independence of their $k$ normalized jets.

\subsection{Orbit determinant and local bounds}
For a large integer $D$ take $N=(D+1)^k$ rows indexed by
$0\le a_j\le D$ of monomials $\prod_j h_j^{a_j}$.
Under full rank they are independent over $K$. Their
integer-translate columns span the ambient $\M(\C)^N$:
otherwise the nonzero annihilator space is shift-invariant,
and its unique reduced row-echelon basis is fixed by shift,
giving a nonzero relation over $K$. Select $N$ distinct
translates with nonzero determinant and put
\[
 U=(\prod_i h_{i,k}^{D})\det[\prod_j h_{i,j}^{a_j}]_{a,i}.
\]
It is nonzero meromorphically and has logarithmic proximity
as above. Define $M_0=k(k+3)/2$ and $S_0=2(M_0+1)\ell(k-1)$.
Choose $D$ sufficiently large that
\begin{gather*}
 N\ge2(M_0+1)(d+\ell),\quad N/S_0\ge(12c)^{k-1},\\
 (N/S_0)^{k/(k-1)}/(24c)>M_0DN,\quad
 N\ge2(d+1),\quad N>4(d+1)^2M_0D .
\end{gather*}
All are possible because $N=(D+1)^k$, in particular
$N^{1/(k-1)}/D\to\infty$.

At a product zero of order $p$, no translate has a pole.
Call a column occupied when the corresponding function takes
a root of $Q$ there. Absorb the prefactor into columns.
An unoccupied column has order at least $D$ because
$h_{i,k}=P Q'(F_i)/Q(F_i)^2$ vanishes. An occupied column
has pole loss at most $M_0D$. If $O<N/(M_0+1)$ columns are
occupied, positivity follows termwise.

Otherwise consider a root $a$ of multiplicity $\nu$, with
$Q(a+X)=X^\nu R_a(X)$, $R_a(0)\ne0$.
A high zero $F_i-a$ of order $m\ge k$, leading coefficient
$A_i$, gives $p=(\nu+1)m-k$ and leading product
$R_a(0)(m)_k A_i^{\nu+1}$, fixing $m$ and at most
$\nu+1$ choices of $A_i$. If two have equal $A_i$ but
first differ at exponent $j>m$, the leading product
difference is proportional to $(j)_k+\nu(m)_k>0$,
impossible; lower terms of $R_a$ and products of multiple
discrepancies have higher order. Thus at most $d+\ell$ high
occupied columns exist. Pigeonhole among the other occupied
columns to obtain $B\ge N/S_0$ with one common root $a$
and order $1\le m<k$.

\subsection{Low-root Laurent parameters}
Write $F_i=a+A_i t^m W_i(t)$, $W_i(0)=1$,
$L=t\partial_t$, $L_{m,j}=\prod_{u=0}^{j-1}(m+L-u)$.
Then
\[
 L_{m,k}W_i=
 \frac{A_i^{-\nu-1}t^{k-(\nu+1)m}P}
 {W_i^\nu R_a(A_i t^m W_i)}.
\]
Because $p\ge\nu m$, the forcing begins at order at least $k-m$.
The diagonal coefficient $(m+j)_k$ vanishes precisely at
$0\le j<k-m$; name $A_i\ne0$ and the $k-m-1$ lower
unit coefficients as parameters. All later ones are recursively
determined from earlier indices. Define the absolute degree
of a Laurent parameter monomial $A^e\prod U_i^{v_i}$ to be
$|e|+\sum v_i$. Every coefficient of $W$ at index $j$
has absolute degree at most $cj$ in the $q=k-m\le k-1$
parameters. Indeed expand $R_a^{-1}(X)$ in powers of $X$.
A term of forcing index $p'\ge1$ and reciprocal index $v\ge0$
has explicit $A$ exponent $v-(\nu+1)$ and earlier unit
power coefficients of total index $j-p'-mv$. Inversion of
units with constant one and multiplication preserve degree
bounds by convolution. Hence its degree is at most
$|v-(\nu+1)|+c(j-p'-mv)\le cj$, by $|v-(\nu+1)|\le v+c$.
Induction proves the claim without requiring convergence for
arbitrary parameter values. The scaled jets
\[
 t^j h_{i,j}=L_{m,j}W_i
 \left(\frac\nu{W_i}+\sum_{a'\ne a}
          \frac{n_{a'} A_i t^m}{a-a'+A_i t^m W_i}\right)
\]
preserve the bound. The off-root denominators have nonzero
constant terms independent of the parameters, and $A_i t^mW_i$
has the same degree bound. Multiply every prefactor-absorbed
column by $t^{M_0D}$; the matrix becomes analytic and its
selected group retains the grading (extra power shifts are
nonnegative).

Set $L_* =\lfloor B^{1/(k-1)}/(6c)\rfloor\ge
B^{1/(k-1)}/(12c)\ge1$. Modulo $t^{L_*}$ the selected
columns are scalar combinations of common vectors indexed
by Laurent monomials, at most
\[
 (2c(L_*-1)+1)(c(L_*-1)+1)^{q-1}
 \le (3cL_*)^{k-1}\le B/2.
\]
Multilinearity and alternation force at least $B/2$
remainder factors divisible by $t^{L_*}$ in every nonzero
term of the normalized determinant. Thus its order is at
least
\[L_*B/2\ge(N/S_0)^{k/(k-1)}/(24c)>M_0DN,\]
larger than the exact total order lost by rescaling.

\subsection{Genuine poles}
At a product pole all translates have the same pole
order $b\ge1$ and at most $d+1$ possible leading coefficients,
by the leading product $c_Q(-b)_k A^{d+1}$. A group
$B\ge N/(d+1)\ge2$ shares a leading coefficient $A$.
Write $F_i=A t^{-b}W_i$, $W_i(0)=1$,
$V_i=A^{-1}t^b/W_i$ and $R(Z)=Z^d Q(1/Z)/c_Q$, $R(0)=1$.
The identity
\[
 W_i^dR(V_i)L_{-b,k}W_i=t^{(d+1)b+k}P/(c_Q A^{d+1})
\]
has common analytic right side. At index $j\ge1$ the
diagonal is $(j-b)_k+d(-b)_k$, since the nonconstant part
of $R(V_i)$ has positive power shift and uses lower coefficients.
It never vanishes for even $k$; for odd $k$ it is negative
before $j-b\ge k$ and strictly increasing thereafter.
Thus at most one coefficient resonates; name its actual
value as a single parameter if present. Recursive solution,
multiplication and inversion show parameter degree at most
the coefficient index, also for the scaled jets
$t^j h_{i,j}=(L_{-b,j}W_i/W_i)(d-V_iR'(V_i)/R(V_i))$.
Expanding the normalized columns by parameter powers,
nonzero alternating terms require distinct exponents among
the $B$ columns and spend at least $B(B-1)/2$ powers of
$t$. With no resonance the determinant vanishes identically.
Otherwise this order is at least $N^2/[4(d+1)^2]>M_0DN$,
giving positivity after unscaling.

The nonzero auxiliary has an entire representative vanishing
at every zero and pole of $P$. Jensen gives
$Z(r)\le N(r,1/U)\le m(r,U)+O(1)
=O(\log(1+Z)+\log r)$ on unbounded good radii, contradicting
$Z(r)\ge c_0r$ by absorption. Full rank is impossible.

\section{Higher orders: rank-one exclusion}
\begin{theorem}\label{rankonehigher}
Let $K$ be a characteristic-zero differential field containing
$\C$ as constants and having no primitive of one. If $P\in K^\times$
with $P'\ne0$, $Q\in\C[X]$ has positive degree, and $k\ge3$,
there is no differential extension with $x$ transcendental over $K$,
$y=x'$ algebraic over $K(x)$ and $Q(x)x^{(k)}=P$.
\end{theorem}
\begin{proof}
Extend $K$ to its algebraic closure $L$ with the unique derivation.
No element there has derivative one: its normalized trace from a
finite extension would give a primitive in $K$.
Pass to a finite Galois closure $F/L(x)$ of $L(x,y)$. Differentiating
a separable minimal polynomial makes $L(x,y)$ derivative-stable;
the derivation extends to $F$. For each conjugate $y_\sigma$
conjugate the derivation by $\sigma$, so that
$D_\sigma x=y_\sigma$ and $D_\sigma^k x=P/Q(x)$.
This avoids assuming that an arbitrary automorphism commutes with
the original derivation.

At a finite $a\in L$ take a tame Puiseux chart $x=a+t^e$, $e\ge1$;
at infinity take $x=t^{-e}$. The conjugated derivation transports
to $D=\partial_0+v\theta$ where $\theta=t\partial_t$,
$\partial_0$ differentiates coefficients, and
$v=(y_\sigma-a')/(e t^e)$ at a finite place or
$v=-t^e y_\sigma/e$ at infinity. Agreement on $L,x$ extends by
separability. In the computations below write $y$ for a conjugate.
If $\ord v<0$ and $\ord w\ne0$, the leading Euler term gives
$\ord Dw=\ord w+\ord v$; for regular $v,w$, $Dw$ is regular
and its constant coefficient is the coefficient derivative.

At a finite nonroot of $Q$, $y$ is regular: a pole gives negative
$\ord v=\ord y-e$ and forces a pole of $D^{k-1}y=P/Q(x)$.
At infinity $\ord_t y\ge-e$ by the same reasoning.
Set $W=t^e$ and $h_j=W D^j x$.
Since $DW=-W h_1$, $D h_j=h_{j+1}-h_1h_j$; induction makes
every $h_j$ regular. Their constant coefficients satisfy
$A_0=1$, $A_j'=A_{j+1}-A_1 A_j$, and $A_k=0$ because
$t^e P/Q(t^{-e})$ has positive order. If the least positive zero
index $m$ were greater than one, $(A_{m-2}/A_{m-1})'=1$,
impossible. Thus $A_1=0$ and $y/x$ has zero constant coefficient
at infinity.

\paragraph{Leading balance at roots.}
At a complex root $a$ of multiplicity $r\ge1$, put
$X=x-a=t^e$, $s=e-\ord_t y$. Since $a'=0$, regularity of
$D$ would contradict the pole of $D^kX=P/Q(a+X)$ if $s\le0$.
Moreover $s\nmid e$: for regular $w$, $\ord Dw\ge-s+1$;
if $\ord Dw\le-s$ then $w$ has negative order and dominance
gives $\ord Dw=\ord w-s$. Inductively no iterate of a regular
series has order a negative integral multiple of $s$.
If $s\mid e$, the required final order $-re$ would be such
a multiple. Thus $\ord D^j X=e-js$ at every step and
$ks=(r+1)e$. Put $\alpha=e/s=k/(r+1)$, nonintegral.
Write $y=C t^{e-s}+\cdots$, $C\ne0$.
Leading coefficients of $D^jX$ obey
$A_0=1$, $A_{j+1}=C(e-js)A_j/e$.
The equation at $j=k$ gives $C^k/P\in\C^\times$.
Fix $b\in L$ with $b^k=P$, then all leading $C$ belong to
$b\C^\times$ and $kC'/C=P'/P$.

\paragraph{Nonresonance.}
For each rational $0<\gamma\le1$,
\[
 (\alpha+\gamma)_k+r(\alpha)_k\ne0 .
\]
For $r\ge2$ set $d_*=r+1\ge3$. The reflection identity
$|(u)_k|\pi=|\sin\pi u|\Gamma(u+1)\Gamma(k-u)$ for
$0\le u<k$ and log convexity of $\Gamma$ yield
\[
 \Gamma(\alpha+\gamma+1)\Gamma(k-\alpha-\gamma)
 \le \tfrac75\Gamma(\alpha+1)\Gamma(k-\alpha).
\]
Indeed $\alpha+1<k$ and $(\alpha+1)/(k-\alpha-1)\le7/5$:
for $k=3$ we have $d_*\ge4$ by nonintegrality; for $k\ge4$
use $\alpha\le k/3$. Meanwhile
$r|\sin\pi\alpha|\ge(d_*-1)\sin(\pi/d_*)>7/5$,
by the exact value $\sqrt3$ for $d_*=3$ and the chord bound
for $d_*\ge4$. Hence $|(\alpha+\gamma)_k|<r|(\alpha)_k|$.
For $r=1$, $\alpha=k/2$ nonintegral makes $k$ odd.
A zero would make $z=k+2\gamma$ a rational root of the
monic integer polynomial
$\prod_{i=0}^{k-1}(z-2i)+\prod_{i=0}^{k-1}(k-2i)$,
so an integer. The only possible integers $k+1,k+2$ are
excluded: $k+1$ makes the first product zero, while $k+2$
gives $(\alpha+1)_k/(\alpha)_k=-(k+2)/(k-2)\ne-1$.

\paragraph{Coefficients before the derivative contribution.}
Expand in a Laurent series:
\[y=C t^{e-s}+\sum_{l\ge1}c_l t^{e-s+l}.\]
In an iterate $D^jX$ relative to its leading expected order
$e-js$, an Euler term involving $c_l$ costs shift $l$, and
coefficientwise differentiation costs shift $s$. Thus the
coefficient of $D^kX$ at relative shift $l<s$ is a homogeneous
polynomial of degree $k$ in $C,c_1,\ldots,c_l$, linear in $c_l$.
To compute that linear coefficient, let $\beta=c_l/C$,
$\gamma=l/s$, and track the relative coefficient $R_j$
divided by nonzero leading $A_j$. It obeys
\[
 (\alpha-j)R_{j+1}=(\alpha-j)\beta+
             (\alpha+\gamma-j)R_j,\qquad R_0=0.
\]
Induction yields
$[(\gamma+1)R_j+(\alpha-j)\beta](\alpha)_j
=\alpha\beta(\alpha+\gamma)_j$.
Since $\alpha-k=-r\alpha$, the linear coefficient at $k$
is nonzero by nonresonance. The forcing coefficients of
$P/Q(a+t^e)$ divided by $C^k$ are complex constants,
so induction on $l<s$ makes $c_l/C\in\C$.
Every negative-power coefficient of $y$ therefore belongs to
$b\C$, since negative exponents lie strictly before shift $s$.

\paragraph{The coefficient at relative shift $s$.}
Put $B=c_s$, the coefficient of $t^e=X$ in $y$.
At shift $s$ the purely Euler terms whose shifts are all less
than $s$ have normalized sum in $\C$; the terms containing $B$
must have all other shifts zero. A coefficientwise derivative
can occur only once and with all Euler shifts zero; it
differentiates the leading $A_j$, with $A_j'=j(C'/C)A_j$.
Thus the combined contributions of the latter two types
are the normalized coefficients of the recurrence
\[
 q_j R_{j+1}=q_j B/C+(q_j+s)R_j+e j C'/C^2,
 \quad q_j=e-js,\quad R_0=0 .
\]
The actual target and the omitted purely Euler terms have
constant normalized coefficients. Hence $R_k=\rho_\sigma\in\C$.
Using $R_1=B/C$ and $q_j+s=q_{j-1}$, sum for $1\le j<k$:
\[
 q_{k-1}\rho_\sigma-e B/C
 =\bigl(\sum_{j=1}^{k-1}q_j\bigr) B/C+e k(k-1)C'/(2C^2).
\]
Substitute $ks=(r+1)e$, $kC'/C=P'/P$ and rearrange to obtain
\begin{equation}\label{eq:Qresidue}
 ((r+1)(k-1)-2k)B=(k-1)P'/P
                      -2(1-(k-1)s/e)C\rho_\sigma .
\end{equation}
The formula retains constant forcing contributions from the
lower coefficients of $Q$; it does not assume these vanish.

\paragraph{Trace.}
The rational Galois trace $U(x)=\sum_\sigma y_\sigma\in L(x)$
is regular away from the complex roots of $Q$, and at every root
its principal-part coefficients are in $b\C$ by the calculation
before shift $s$. A common Puiseux chart covers all conjugates;
summing and selecting the integral negative powers preserves
this coefficient property. At infinity $U/x$ is regular with
zero constant coefficient, so the polynomial part of $U$ is
constant. Thus $U(x)=A+b R_0(x)$ with $A\in L$ and
$R_0\in\C(x)$ strictly proper. At a fixed root $a$ the
coefficient of $X^1$ in $U$ lies in $b\C$ and is $\sum_\sigma B$.
Sum~\eqref{eq:Qresidue} over conjugates. The left side and the
last terms on the right are in $b\C$; consequently
$P'/P=c_0 b$ for some nonzero $c_0\in\C$.
Then $(b^{-1})'=-c_0/k$, giving a primitive of one in $L$.
Contradiction, without division by the factor multiplying $B$.
\end{proof}
For the periodic coefficient field, constants are $\C$ and
no primitive of one exists. The product is nonconstant, so $P'\ne0$.
Under no return $f$ is transcendental over $K$, since every
translate would otherwise be among the finitely many roots of
its polynomial over $K$. Rank one implies $f'$ algebraic
over $K(f)$, so the theorem excludes it.

\section{Higher orders: intermediate ranks}
\label{sec:intermediate}
We give the precise transfer of the amplitude degeneration. Assume
$k\ge3$, $d\ge2$ and $2\le r\le k-1$, where $r$ is the
transcendence degree of the jet field $E$ over the periodic field $K$.
Put $m=k-1$, $x_i=f^{(i)}$ and $Dx_m=P/Q(x_0)$.
Under no return $x_0$ is transcendental over $K$. Write $c_Q$ for
the leading coefficient of $Q$.

\subsection{Nonemptiness of the amplitude fiber}
Adjoin a differential constant $\epsilon$ and put
$Y_i=\epsilon x_i$ and $A=K[\epsilon,Y_0,\ldots,Y_m]$.
We claim that $Y_0\notin\sqrt{\epsilon A}$. Otherwise comparison
of coefficients of $\epsilon$ gives
\[
 x_0^N=G(x_0,\ldots,x_m),\qquad \deg G<N
\]
for some $N>0$. Include this relation among generators $F_l$ of
the prime ideal of polynomial relations of the jets. The vector
field $\delta=\partial_K+\sum_{i<m}X_{i+1}\partial_{X_i}
 +(P/Q(X_0))\partial_{X_m}$ preserves the localized ideal.
Clearing denominators, for each generator there are polynomial
identities
\[
 Q(X_0)^{e_l}\left(F_l^{\partial}
 +\sum_{i<m}X_{i+1}\partial_iF_l\right)
 +P Q(X_0)^{e_l-1}\partial_mF_l=\sum_j B_{lj}F_j.
\]
Here $e_l\ge1$ and $F_l^\partial$ denotes coefficient differentiation.

For clarity, complex points of the jet relations can be obtained
with arbitrarily large first coordinate without evaluating the
entire meromorphic coefficient field. Over $K(x_0)$, take a
maximal ideal in the finite-type algebra generated by the other
coordinates; by Zariski's lemma its residue field is finite
separable. A primitive element expresses the coordinates by
polynomials in a root of a monic polynomial over $K(x_0)$.
The finitely many identities $F_l=0$ in this extension reduce
to polynomial remainder identities. Clear a common nonzero
denominator $q(x_0)$. Choose a complex center $z_*$ where all
finitely many meromorphic coefficients occurring in these
identities and the vector-field identities are regular, and
where one nonzero coefficient of $q$ is nonzero. A small closed
disk about $z_*$ remains regular. Evaluate those finite data at
$z_*$: for any complex first coordinate $X$ outside the roots
of the specialized denominator, a root of the specialized monic
polynomial supplies the other coordinates. We thus have complex
initial vectors $y^{(j)}$ satisfying all the specialized relations,
with $|y_0^{(j)}|\to\infty$.

Set $R_j=\max_i|y_i^{(j)}|$ and $v_j=y^{(j)}/R_j$; pass to a
subsequence with $v_j\to v_*$ of norm one. The free flow
$(T_hv)_i=\sum_{l=i}^m h^{l-i}v_l/(l-i)!$ gives the polynomial
$A_h(v)=(T_hv)_0$. Among $2m+1$ evenly spaced rays, at least
one stays a fixed positive angular distance from every root
of each $A_h(v_j)$, since each root excludes at most two rays
when the separation angle is chosen sufficiently small.
Pass to a further subsequence with the same unit direction $\xi$.
The product factorization yields
$|A_{t\xi}(v_j)|\ge c|v_{j,0}|$ for all $t\ge0$, with $c>0$
independent of $j$. Choose a fixed $t_*>0$ within the regular
disk with $A_{t_*\xi}(v_*)\ne0$.

Let $B_j=c|y_0^{(j)}|/2$, and choose $M$ bounding the norm of
$T_{t\xi}$ on $[0,t_*]$. For continuous paths $\alpha$ within
$B_j/(MR_j)$ of $v_j$, one has $|R_j A_{t\xi}(\alpha(t))|\ge B_j$.
For $|z|,|w|\ge B_j$ and large $j$, the factorization of $Q$
and the telescoping difference of reciprocal products give
\[
 |Q(z)|^{-1}\le C B_j^{-d},\qquad
 |Q(z)^{-1}-Q(w)^{-1}|\le C'B_j^{-d-1}|z-w|.
\]
This estimate does not require the segment from $z$ to $w$ to
remain outside the disk. In free-flow coordinates the integral
map is
\[
 \alpha_i(t)=v_{j,i}+\frac1{R_j}\int_0^t
 \frac{\xi P(z_*+s\xi)(-s\xi)^{m-i}}
 {(m-i)!Q(R_jA_{s\xi}(\alpha(s)))}\,ds.
\]
The numerator is uniformly bounded. The displacement is
$O(R_j^{-1} B_j^{-d})$ and the Lipschitz constant is
$O(B_j^{-d-1})$. For large $j$ this is a contraction of the
closed tube. Its fixed point yields a synthetic solution
$y(t)=R_j T_{t\xi}\alpha(t)$ of the jet system along the ray.
All denominators $Q(y_0(t))$ stay nonzero. By the cleared
vector-field identities, the evaluated generator values satisfy
a homogeneous linear system with continuous coefficients; their
initial values vanish and hence so do their values at $t_*$.
In particular the pure-power relation still holds. Dividing by
$R_j^N$ at the endpoint and taking the limit gives
$A_{t_*\xi}(v_*)^N=0$, a contradiction.

\subsection{Valuation and the first forcing coefficient}
Choose a minimal prime over $(\epsilon)$ avoiding $Y_0$.
It has height one by the principal ideal theorem. As $A$ is a
finite-type domain over a field with fraction field $E(\epsilon)$,
the dimension formula for affine domains gives residue
transcendence degree $r$. Normalize $A$ in its fraction field;
normalization is finite for finite-type algebras over a field.
A prime above the chosen prime has height one (lying over,
incomparability and the same affine dimension formula).
Its localization is a discrete valuation ring, with
$v(\epsilon)=e_0>0$, $Y_0$ a unit, and residue field of
transcendence degree $r$ over $K$.

Adjoin an indeterminate $\tau$ with $D\tau=1$ and extend the
valuation by the Gauss rule. Define
\[
 C_i=\sum_{j=i}^m\frac{(-\tau)^{j-i}}{(j-i)!}Y_j,
 \qquad Q_\epsilon(Y)=\epsilon^dQ(Y/\epsilon).
\]
Free-flow cancellation gives
\[
 DC_i=\frac{\epsilon^{d+1}P(-\tau)^{m-i}}
 {(m-i)!Q_\epsilon(Y_0)}.
\]
The denominator is a unit with residue $c_Q\bar Y_0^d$.
Choose $S$ of size $r$ among the $C_i$ whose residues are
algebraically independent over $K(\tau)$. The invertible
free-flow transformation shows that these form a transcendence
basis of the residue field. The coefficient subfield
$K(\tau,C_S)$ is trivially valued: this follows by reducing
each nonzero polynomial in the selected coordinates, then
taking fractions. The ambient field is finite separable over
$K(\tau,C_S)(\epsilon)$, since $\epsilon$ has positive valuation
and is consequently transcendental over the coefficient subfield.

Completion and tame Laurent expansion embed this field into
$F_0((u))$, where $F_0$ is an algebraic closure of
$K(\tau,C_S)$, preserving the coefficient subfield, and
$\epsilon=u^{e_0}$. In detail, the finite separable residue
extension admits a coefficient section by lifting a primitive
element's separable minimal polynomial by Hensel's lemma.
The completed discrete valuation field is Laurent series in
a uniformizer over that section. Extending coefficients to
$F_0$, take an $e_0$-th root of the unit in the expression for
$\epsilon$; the resulting uniformizer is a formal change of
variable with nonzero linear term. This gives the asserted
normalization and series coordinates with no negative powers
for each $C_j$.

Let $\partial_0$ act on $K$ by its derivative and on $\tau$
by $1$, fixing $C_S$; let $\partial_i$ be coordinate
derivations in $C_i$ for $i\in S$. Extend by separability to
$F_0$ and coefficientwise to the Laurent field fixing $u$.
The commutators vanish since they do so on the rational
base. The constants of $\partial_0$ on $F_0$ are the relative
algebraic closure $F=\overline{\C(C_S)}$ therein. Indeed $K$
has constants $\C$ and no primitive of $1$ (a meromorphic
primitive would be $z+c$, not periodic).
For a rational $\partial_0$-constant in $K(\tau)$, a reduced
monic denominator divides its derivative, which has smaller
degree; if a monic constant polynomial has positive degree,
its next coefficient would have derivative a nonzero integer.
The denominator and then numerator thus have degree zero.
Adjoining the constant indeterminates $C_S$, the same argument
with leading monomials in those variables gives constants
$\C(C_S)$. A monic minimum polynomial of an algebraic constant
has constant coefficients by separability and minimality.
This proves the assertion.

If $\iota$ denotes the embedding, the derivation
$\mathcal D=\partial_0+\sum_{i\in S}\iota(DC_i)\partial_i$
agrees with $D$ on $K(\tau,C_S)(\epsilon)$ and thus on its
finite separable extension. Write $\iota(C_j)=\sum_{q\ge0}W_{j,q}u^q$.
Every forcing coefficient starts at order $H=(d+1)e_0$.
Thus $\partial_0W_{j,q}=0$ for $q<H$. Put
$p(X)=\sum_{j=0}^m W_{j,0}X^j/j!\in F[X]$. It is nonzero since
$p(\tau)=\bar Y_0\ne0$; if constant, all but one free-flow
residue would vanish, contradicting $r\ge2$.
Comparing the coefficient at $H$ (the only contributing
convolution indices are $H,0$) now gives
\begin{equation}\label{forcing}
 \partial_0 W_{j,H}=\frac{P}{c_Q}
 \left(B_j(\tau)-\sum_{i\in S}\partial_iW_{j,0}B_i(\tau)\right),
 \qquad B_j(X)=\frac{(-X)^{m-j}}{(m-j)!p(X)^d}.
\end{equation}
In particular every lower coefficient of $Q$ has disappeared.

\subsection{Residues and the tangent obstruction}
The tangent space $\mathcal T=\operatorname{span}_F\{\partial_i p:i\in S\}$
is proper in $F[X]_{\le m}$ since $r\le m$.
Write $D_p(X)=\prod_a(X-a)^{d m_a}$, where $m_a$ is the
multiplicity of a root of $p$. At a root $a$, use the finite
ramified Laurent chart $\tau=a+t^e$ for the algebraic
coefficients of \eqref{forcing}, over the algebraic closure
of $K(C_S)$ in $F_0$. The root is horizontal and the
derivation in that chart is
$\delta+e^{-1}t^{1-e}\partial_t$. For any Laurent series $g$
with finite principal part the finite Taylor-residue telescope is
\[
 \sum_{\ell=0}^J\frac{\delta^\ell}{\ell!}
 [t^{-e(\ell+1)}](\delta+e^{-1}t^{1-e}\partial_t)g
 =\frac{\delta^{J+1}}{J!}[t^{-e(J+1)}]g=0
\]
for sufficiently large $J$. Applying this to \eqref{forcing}
coordinatewise and using the binomial theorem gives
\[
 V_a(X)=\sum_{\ell<dm_a}\frac{(P/c_Q)^{(\ell)}}{\ell!}
 [w^{-\ell-1}]\frac{(X-a-w)^m}{D_p(a+w)}
 \in\mathcal T\otimes_F\overline{K(C_S)}.
\]
(The nonzero leading coefficient of $p$ and common factorial
are removed by scalar multiplication.)

If $P$ has a pole then its successive derivatives are
$\C$-linearly independent by their distinct pole orders;
the Wronskian criterion and extension of the derivation imply
independence over the horizontal constants $F$. Applying any
annihilator of $\mathcal T$ shows that every individual
principal-part coefficient in this sum is in $\mathcal T$.
If $\deg p<m$, the highest principal-part coefficient is
a nonzero multiple of $(X-a)^m$, impossible. Otherwise choose
a nonzero annihilator $Y\in F[X]_{\le m}$ under the
nondegenerate apolar pairing normalized by
$\langle Y,(X-b)^m\rangle=Y(b)$. All negative Laurent
coefficients of $Y(X)/D_p(X)$ vanish at every root, so
$D_p\mid Y$, impossible since $\deg D_p=dm>m$.

For entire $P$ with a zero, use the same Wronskian argument.
A polynomial in the constant-coefficient derivative
annihilating $P$ must, if one exists, have a minimal monic
generator. Its roots are exponential frequencies. A lone
root of multiplicity one gives a zero-free exponential;
a repeated lone root gives a primitive of $1$ in $K$ by
taking the quotient of the last two nonzero successive
iterates of $D-\lambda$. Thus there are two distinct roots
$\lambda,\mu$, with $\lambda\ne0$. If no annihilator exists,
choose any two distinct constants with one nonzero.
The Wronskian criterion also shows that extension to $F$
does not create new independent linear relations among the
derivatives. Applying horizontal annihilators of $\mathcal T$
to $V_a$ therefore gives, for each root $a$ of $p$,
\[
 \sum_{\ell<dm_a}\frac{\nu^\ell}{\ell!}
 [w^{-\ell-1}]\frac{(X-a-w)^m}{D_p(a+w)}\in\mathcal T,
 \qquad \nu=\lambda,\mu.
\]
We use the algebraic twisted-residue obstruction proved in
\cite[Section~8]{GYEntire}: in an algebraically closed
characteristic-zero field, with integer exponent $d\ge2$
and $m\ge2$, a positive-degree polynomial $p$ of degree at
most $m$ and proper tangent space spanned by coefficient
derivatives of $p$ cannot contain these twisted residues
at every root for two distinct frequencies, one nonzero.
The precise tangent divisibility used there is
$(X-a)^{m_a-1}\mid\partial_i p$, which follows by
differentiating the factorization of $p$.
The obstruction treats degree below $m$ (constant apolar
annihilator), full degree with simple roots, and repeated
roots. In the repeated case, writing $b,c,s$ for minimum
multiplicity, maximum multiplicity and number of distinct
roots, the two residue bounds are
$(d+1)c+s\le m+3$ and $m+2\le(d+1)b+s$.
They force $b=c$; the equal-multiplicity obstruction completes
the contradiction. All its hypotheses are thus exactly
those of the homogeneous weight with exponent $d$, and
no analytic claim about a nonhomogeneous weight is imported.
This excludes every intermediate rank.

\section{Assembly and verification status}
For $k\ge3$, weights with only one distinct root reduce after
translation of $f$ and scaling of the product to the
generalized meromorphic monomial theorem \cite{GY}.
For a weight with at least two distinct roots, $P$ is
nonzero, and under no return it cannot be constant:
a pole of $f$ produces a pole of $P$, and otherwise Picard's
theorem forces $f$ to take at least one root of $Q$, giving
a zero of the nonzero entire product. The polynomial
relations of each translate over $K$ coincide. Rank zero
would put every translate of $f$ among the finitely many
roots of a fixed nonzero polynomial over $K$, giving a
positive integral return. Rank one, intermediate ranks and
full rank have each been excluded above under no return.
The preceding first- and second-order arguments cover the
remaining orders and the even-order pole refinement gives
its stated uniform bound. This proves Theorem~\ref{main}.

\begin{theorem}[Power weights]
If $Q_0$ is a nonconstant complex polynomial and $n,k\ge1$
are integers, then periodicity of $Q_0(f)^n f^{(k)}$ with
nonzero period $T$, for nonpolynomial meromorphic $f$,
implies periodicity of $f$ with period $qT$ for some positive
integer $q$. For $k=1$ or even $k$ with a pole of $f$, one
may take $q\le n\deg Q_0+1$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{main} with $Q=Q_0^n$, of degree
$n\deg Q_0$.
\end{proof}
\paragraph{Verification status.}
The monomial theorem used as a special case is formally
verified in the unified Lean release accompanying
\cite{GY}. This polynomial-weighted extension is a new
classical proof, not a Lean-certified theorem. Its arguments
were developed and independently checked with substantial
AI assistance. Human expert review has not yet been
obtained. The author takes responsibility for the contents; no
priority claim is made.


\begin{thebibliography}{99}

\bibitem{LWY}
K. Liu, Y. Wei and P. Y. Yu,
\emph{Generalized Yang's Conjecture on the periodicity of entire
functions}, Bull. Korean Math. Soc. \textbf{57} (2020), 1259--1267.

\bibitem{LZ}
Z. Latreuch and M. A. Zemirni,
\emph{On a theorem of A. and C. R\'enyi and a conjecture of C. C. Yang
concerning periodicity of entire functions}, Anal. Math.
\textbf{48} (2022), 111--125.
\href{https://arxiv.org/abs/2103.12182}{arXiv:2103.12182}.

\bibitem{ZLL}
M. A. Zemirni, I. Laine and Z. Latreuch,
\emph{New findings on the periodicity of entire functions and their
differential polynomials}, Mediterr. J. Math. \textbf{20} (2023),
article~136.
\href{https://doi.org/10.1007/s00009-023-02351-z}
{doi:10.1007/s00009-023-02351-z}.

\bibitem{Laine}
I. Laine, \emph{Nevanlinna Theory and Complex Differential Equations},
de Gruyter, Berlin and New York, 1993.

\bibitem{GY}
S. Jeddi, \emph{Generalized Yang periodicity for meromorphic functions
with a pole}, preprint, version 2, Zenodo, 2026,
\href{https://doi.org/10.5281/zenodo.25615728}{doi:10.5281/zenodo.25615728}.
Exact unified Lean theorem: \texttt{generalized\_yang\_periodicity\_meromorphic\_all\_positive}.

\bibitem{GYEntire}
S. Jeddi, \emph{On the generalized Yang periodicity conjecture},
preprint, Zenodo, 2026,
\href{https://doi.org/10.5281/zenodo.25607714}{doi:10.5281/zenodo.25607714},
Sections 5--8.
\end{thebibliography}
\end{document}